\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,booktabs,xcolor,geometry,fancyhdr}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}

\definecolor{ink}{HTML}{17283B}
\definecolor{sea}{HTML}{006866}
\definecolor{mute}{HTML}{465E71}
\definecolor{ruleline}{HTML}{A8BEBD}
\hypersetup{
  pdfencoding=auto,
  colorlinks=true,
  linkcolor=sea,
  urlcolor=sea,
  citecolor=sea,
  pdfauthor={Mikhail Ivanov},
  pdftitle={Infinitely many composite numbers pass six Baillie-PSW tests},
  pdfsubject={Baillie-PSW, Lucas pseudoprimes, Lean 4}
}

\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleline}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}
\newcommand{\sub}[1]{\par\addvspace{7pt}{\sffamily\bfseries\large\color{sea}#1}\par\nobreak}
\newcommand{\parthead}[2]{\clearpage\pdfbookmark[1]{#1. #2}{sec#1}{\fontsize{18}{22}\selectfont\bfseries\color{ink}\textcolor{sea}{#1}\enspace #2\par}\vspace{2pt}}
\newcommand{\lead}[1]{{\bfseries\color{sea}#1}\enspace}
\newcommand{\markend}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\source}[1]{\par\vfill{\color{ruleline}\hrule height .45pt}\vspace{3pt}\par{\small\color{mute}\sffamily #1\par}}
\newcommand{\begtitle}{\thispagestyle{opening}\pdfbookmark[1]{Infinitely many composite numbers pass six Baillie-PSW tests}{opening}
{\sffamily\bfseries\small\color{sea}NUMBER THEORY   /   LEAN 4 WALKTHROUGH\hfill 20 December 2026\par}
\vspace{3pt}{\color{sea}\hrule height 1.1pt}\vspace{13pt}
{\fontsize{24}{28}\selectfont\bfseries\color{ink}Infinitely many composite numbers\\pass six Baillie--PSW tests\par}
\vspace{3pt}%
{\setlength{\parskip}{0pt}%
{\large Mikhail Ivanov}\hfill
{\small\sffamily\href{https://orcid.org/0009-0007-3161-3458}{ORCID\enspace\mbox{0009-0007-3161-3458}}}\par
{\small\sffamily\color{mute}St Petersburg State University\par}}%
\vspace{4pt}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\res}{\mathcal R}

\newcommand{\con}[1]{\pmod{#1}}

\newcommand{\tagref}[1]{\textcolor{sea}{\textsf{[#1]}}}
\newcommand{\byref}[2]{\par\hangindent=1.85em\hangafter=1\makebox[1.85em][l]{\tagref{#1}}#2\par}

\newcommand{\versiondoi}{10.5281/zenodo.25456332}
\newcommand{\projecturl}{https://github.com/ivanovmp/bpsw-refutation-lean}
\newcommand{\revision}{abe71f253aeb301fbc12f47b8e624fccdc6270bc}
\newcommand{\repofile}[2]{\href{\projecturl/blob/\revision/#1}{\id{#2}}}
\newcommand{\statements}{\repofile{Statements.lean}{Statements.lean}}
\newcommand{\commonfile}{\repofile{variants/Variants/Common.lean}{Common.lean}}
\newcommand{\runurl}{\projecturl/actions/runs/50636616101}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\begtitle

\lead{Abstract.} Infinitely many squarefree composite integers pass six Baillie--PSW tests simultaneously, including the enhanced test of Baillie, Fiori and Wagstaff (2021). More precisely, for every bound \(B\) there is such an integer \(N\) with a prime divisor \(a\) satisfying \(B<a<N\). The first admissible discriminant for these integers is \(-15\). Consequently both parameter rules give \(P=1\) and \(Q=4\), and the two extra congruences of the enhanced test follow from the strong-test identities.

The proof is nonconstructive and gives no numerical example. This article is a guide to the \href{\projecturl}{Lean~4 formalization}. The full proof is in the source files.

\sub{1\quad The question and the main result}
The Baillie--PSW test combines a base-two test with a Lucas test \tagref{1, 2}. The six versions in \S\,2 differ in the strength of these tests, the choice of Lucas parameters and the extra checks in \tagref{3}. Each accepts every prime. Can any of them reject every composite?

Write \(\res\) for the residue class \(20021\bmod 120120\). Equivalently, \(x\in\res\) if
\[
 x\equiv5\con8,\quad x\equiv2\con3,\quad
 x\equiv1\con{5\cdot7\cdot11\cdot13}.
\]
\lead{Theorem 1.} For every \(B\in\N\) there exist a squarefree composite \(N\in\res\) and a prime divisor \(a\) of \(N\) with \(B<a<N\) such that, for every prime \(p\mid N\),
\begin{equation}
 p\in\res,\qquad p-1\mid N-1,\qquad p+1\mid N+1.
\end{equation}

\lead{Corollary 1.} For each \(B\), the integer \(N\) in Theorem~1 passes WW, SW, WS and SS with Method~A, the strong test with Method~A*, and the enhanced 2021 test. Thus none of the six predicates characterizes the primes.

Each such \(N\) is also a Carmichael number. If \(\gcd(u,N)=1\), Fermat's little theorem and (1) give \(u^{N-1}\equiv1\pmod p\) for every \(p\mid N\). Squarefreeness gives the same congruence modulo~\(N\).

Section~3 deduces Corollary~1 from Theorem~1. Sections~4--8 outline the proof of Theorem~1. Section~9 explains how to check the formal statements and their dependencies.

\source{Theorem 1\quad \id{BPSW.Variants.full_with_large_prime_divisor} in \commonfile.\\
Corollary 1\quad \id{BPSW.Statements.common} in \statements.}

\parthead{2}{Six versions of the test}
Accept \(2\). Reject the other inputs below \(3\), even integers and perfect squares. For each remaining \(n\), examine
\[
 D_k=(-1)^k(2k+5),\qquad k=0,1,\ldots
\]
in order. Reject if \(1<\gcd(|D_k|,n)<n\). Otherwise stop at the first Jacobi symbol \((D_k/n)=-1\). A gcd equal to \(n\) alone does not cause rejection. The search has a proved stopping bound \(k<2n\).

\lead{Method A.} Set \(P=1\) and \(Q=(1-D_k)/4\).
\quad\lead{Method A*.} Use the same rule except that \(D_k=5\) gives \(P=Q=5\). In either case require \(\gcd(|Q|,n)=1\). We omit optional preliminary trial division.

\sub{Arithmetic conditions}
All congruences below are modulo \(n\). Write \(n-1=2^s d\) and \(n+1=2^t e\) with \(d,e\) odd. Both Lucas sequences satisfy \(W_{j+2}=PW_{j+1}-QW_j\), with
\[
 (U_0,U_1)=(0,1),\qquad (V_0,V_1)=(2,P).
\]
Write \(F,M\) for the two base-two conditions and \(L,S\) for the Lucas conditions.
\begin{align*}
 F &: \quad 2^{n-1}\equiv1,\\
 M &: \quad 2^d\equiv1\quad\text{or}\quad
   2^{2^r d}\equiv-1\ \text{for some }0\le r<s,\\
 L &: \quad U_{n+1}\equiv0,\\
 S &: \quad U_e\equiv0\quad\text{or}\quad
   V_{2^r e}\equiv0\ \text{for some }0\le r<t .
\end{align*}
The enhanced test \tagref{3}, \S\,6, also requires
\[
 H:\quad V_{n+1}\equiv 2Q,\qquad
 E:\quad Q^{(n+1)/2}\equiv Q\left(\frac{Q}{n}\right).
\]
\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Predicate in Lean & Method & Base 2 & Lucas & Extra checks\\
\midrule
\id{WW}           & A  & \(F\) & \(L\) & ---\\
\id{SW}           & A  & \(M\) & \(L\) & ---\\
\id{WS}           & A  & \(F\) & \(S\) & ---\\
\id{SS}           & A  & \(M\) & \(S\) & ---\\
\id{AStar}        & A* & \(M\) & \(S\) & ---\\
\id{Enhanced2021} & A* & \(M\) & \(S\) & \(H,\ E\)\\
\bottomrule
\end{tabular*}
\end{center}
Repeated squaring gives \(M\Rightarrow F\). The identity \(U_{2j}=U_jV_j\) gives \(S\Rightarrow L\) even modulo a composite. These implications compare tests with the same parameters. For the integers in Theorem~1, the two methods agree.

\source{The six definitions and their Boolean equivalences are in \statements, sections 4 and 5.}

\parthead{3}{Why the same integer passes all six tests}
\lead{Proof of Corollary 1.} Fix \(N\) from Theorem~1. Since \(N\equiv5\pmod8\), it is odd and nonsquare. For \(x=N\) and for every prime \(x\mid N\), quadratic reciprocity gives \((D_k/x)=(x/|D_k|)\), since \(D_k\equiv1\pmod4\).
\begin{center}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
\(D_k\)& \(5\)&\(-7\)&\(9\)&\(-11\)&\(13\)&\(-15\)\\
\midrule
\((D_k/x)\)& \(1\)& \(1\)& \(1\)& \(1\)& \(1\)& \(-1\)\\
\(\gcd(|D_k|,x)\)& \(1\)& \(1\)& \(1\)& \(1\)& \(1\)& \(1\)\\
\bottomrule
\end{tabular*}
\end{center}
At \(9\) the symbol is \((x/3)^2\), and at \(-15\) it is \((x/3)(x/5)\). Thus both selectors stop at \(k=5\) for \(N\). They give \(P=1\), \(Q=4\), with \(\gcd(4,N)=1\). Also \((-15/p)=-1\) for every prime \(p\mid N\).

\sub{The strong base-two test}
For each such \(p\), \(v_2(p-1)=v_2(N-1)=2\), so \(c=(N-1)/(p-1)\) is an odd integer by (1). Euler's criterion and \(p\equiv5\pmod8\) give
\[
 2^{(N-1)/2}\equiv\bigl(2^{(p-1)/2}\bigr)^c\equiv(2/p)^c=-1\con p.
\]
Squarefreeness lifts this congruence to \(N\). The exponent is \(2d\) for \(d=(N-1)/4\), so \(r=1<s=2\) works for every factor.

\sub{The strong Lucas test}
Since \(-15\) is a nonsquare modulo \(p\), Frobenius exchanges the roots \(\alpha,\beta\) of \(X^2-X+4\) in \(\F_{p^2}\). In particular \(\alpha^p=\beta\) and \(\alpha\beta=4\), so
\[
 (\alpha/\beta)^{(p+1)/2}=(\alpha/2)^{p+1}=\alpha\beta/4=1.
\]
By (1), \((p+1)/2\) divides the odd integer \(e=(N+1)/2\). Hence \(U_e=(\alpha^e-\beta^e)/(\alpha-\beta)=0\) in \(\F_{p^2}\). This holds for each \(p\mid N\), so \(U_e\equiv0\pmod N\). The implications in \S\,2 now give all five tests without extra checks.

\sub{The two extra congruences}
Since \((4/N)=1\), squaring the base-two congruence yields
\[
 4^e=4\bigl(2^{(N-1)/2}\bigr)^2\equiv4=4(4/N)\con N.
\]
The Lucas doubling identity at the same index then gives
\[
 V_{N+1}=(P^2-4Q)U_e^2+2Q^e=-15U_e^2+2\cdot4^e\equiv8=2Q\con N.
\]
This proves \(E\) and \(H\) for the same \(N\). Since \(N>B\), the set is unbounded.\markend
\source{Formal transfer\quad \id{BPSW.Variants.fullNeighbour_passes_all_six} in \commonfile.}

\parthead{4}{One product for both signs}
To prove Theorem 1, the construction selects a nonempty subset \(A\) of a finite set of primes and one further prime \(a\notin A\). Write \(C=\prod_{p\in A}p\) and \(N=aC\). A single choice of \(A\) must satisfy all congruences. This requirement persists when the moduli themselves depend on \(a\).

\sub{A finite certificate}
\lead{Lemma 2.} Suppose \(A\) and \(a\) are as above, with every prime in \(A\cup\{a\}\) in \(\res\). Let \(d_*,T>0\) and \(t\in\res\) satisfy
\[
 120120\mid d_*,\qquad N\equiv t\pmod{d_*},\qquad T\mid N+1 .
\]
Suppose further that for each \(p\in A\) there are positive \(m_p,j_p\) with
\[
 \begin{aligned}
 p-1&\mid d_*, & t&\equiv1\pmod{p-1},\\
 p+1&=m_p j_p, & \gcd(m_p,j_p)&=1,\\
 m_p&\mid\gcd(d_*,t+1), & j_p&\mid T .
 \end{aligned}
\]
Finally, suppose \(a^2-1=MR\) with \(\gcd(M,R)=1\), \(M\mid d_*\), \(t\equiv a\pmod M\) and \(C\equiv1\pmod R\). Then \(N\) has all the properties in Theorem~1 whenever \(a>B\).

\lead{Proof.} The congruence modulo \(d_*\) puts \(N\) in \(\res\). For \(p\in A\) it gives \(p-1\mid N-1\) and \(m_p\mid N+1\). As \(j_p\mid T\mid N+1\), coprimality gives \(p+1\mid N+1\), including all prime powers. For the new prime,
\[
 N\equiv t\equiv a\pmod M,\qquad N=aC\equiv a\pmod R .
\]
Thus \(N\equiv a\pmod{a^2-1}\). Reduction modulo \(a-1\) and \(a+1\) gives the two required signs. Distinctness gives squarefreeness and \(C>1\) gives \(a<N\).\markend

\sub{Prescribing the signs}
Write \(d_*=8d_-d_+\) for odd coprime integers \(d_-,d_+\), with \(5\cdot7\cdot11\cdot13\mid d_-\) and \(3\mid d_+\). The Chinese remainder theorem gives
\[
 t\equiv4d_-+1\pmod{8d_-},\qquad t\equiv-1\pmod{d_+}.
\]
Then \(t\in\res\) and \(t^2\equiv1\pmod{d_*}\). If \(p-1\mid4d_-\) and \(m_p\mid2d_+\), the required signs follow. We still have to impose the conditions modulo \(T\) and those involving the new prime \(a\).

\sub{Why the residue class matters}
For every \(p\mid N\) the cofactor \(N/p\) is \(1\) modulo \(p-1\) and \(p+1\). It is also \(1\) modulo \(8\), since \(N\equiv p\equiv5\pmod8\). As \(\gcd(p-1,p+1)=2\) and \(v_2(p^2-1)=3\), these facts imply \(N/p\equiv1\pmod{p^2-1}\). In particular, three factors are impossible. At the largest prime \(p\), the other two would have product strictly between \(1\) and \(p^2\). The number of factors is odd by reduction modulo \(3\), so it is at least five.
\source{Certificate\quad \id{NegFifteenProduct.ProductWitness}.\\
Transfer\quad \id{fullNeighbourWitness_of_product}. The modulus \(T\) is unrelated to the Lucas coefficient \(Q\).}

\parthead{5}{Supplying the prime factors}
The elementary certificate in \S\,4 leaves a distribution problem. We need many primes \(p\) whose predecessors have small prime factors, while retaining control of the large prime factors of \(p+1\). This section and the next three give the proof outline of Theorem 1. The notes at the foot of each page identify the relevant Lean modules.

\sub{A weighted lower bound}
Take positive integers \(s,m\), put \(b=24s^2m\), \(x=2^b\), and let \(\mathcal L\) be the primes in
\[
 \bigl(2^{(12s-9)m},\,2^{(12s-3)m}\bigr].
\]
For an ordered tuple \(\boldsymbol\ell\in\mathcal L^{2s}\) let \(D(\boldsymbol\ell)=\prod_i\ell_i\). Repeated factors are allowed. Define
\[
 w(u)=\sum_{\boldsymbol\ell\in\mathcal L^{2s}}
       \mathbf{1}_{D(\boldsymbol\ell)\mid u},\qquad
 \mathcal M=\sum_{\boldsymbol\ell\in\mathcal L^{2s}}\frac1{D(\boldsymbol\ell)}
 =\left(\sum_{\ell\in\mathcal L}\frac1\ell\right)^{2s}.
\]
For every sufficiently large \(s\) and arbitrarily large \(m\) depending on \(s\), the proof gives
\begin{equation}
 \sum_{\substack{x/2<p\le x\\p\ \mathrm{prime},\ p\in\res}}w(p-1)
 \ \ge\ \frac{x\mathcal M}{368640\,b}.
\end{equation}
The distinction between weight and cardinality is important. If a tuple contributes, then \(D(\boldsymbol\ell)>2^{b-18sm}\), so the complementary factor of \(p-1\) is less than \(2^{18sm}\). Each \(\ell_i\) is smaller than \(2^{24sm}\). Hence \(p-1\) is \(2^{24sm}\)-smooth. A count of the available prime factors with multiplicity bounds the number of tuples per \(p\) by \((4s)^{2s}\) for \(s\ge100\).

\sub{Keeping the two signs compatible}
The proof discards primes whose successors violate bounds on products of medium and large prime factors. For the chosen parameters, the loss estimates and (2) leave at least \(\eta_s x/b\) distinct primes where we may take
\[
 \eta_s=\frac{(4(12s-3))^{-2s}}{2\cdot368640\cdot(4s)^{2s}}>0.
\]
Further selection separates the odd primes assigned opposite signs. In the common modulus \(d_*\), each retained small odd prime \(\ell\) is included to a power sufficient for every occurrence up to the size bound \(x+1\). The remaining squarefree parts of the successors contribute to \(T\) in Lemma 2.
\source{Weights and (2)\quad \id{BoxWeight}, \id{BoxDyadic}, \id{BoxPrime.Lower}, \id{MassClosure.prime_mass}.\\
Selection\quad \id{BoxPrime.eventual}, \id{CleanSupply.Raw}, \id{PaidFamily}, \id{PaidPoint}.}

\parthead{6}{The minor-arc estimate}
Interchanging the sums in (2) leads to primes of the form \(1+hD(\boldsymbol\ell)\). The proof compares counts of marked factorizations by Fourier inversion. The major arcs are treated by moment estimates. On the minor arcs, pairs of paths in a finite graph encode a high moment. The graph approach was motivated by the treatment of prime predecessors in \tagref{4}. We describe the last norm estimate explicitly.

\sub{Two estimates for one step}
Let \(f_j(x,\omega)\) denote the vector after \(j\) steps at a vertex \(x\) in a configuration \(\omega\), extended by zero off the active vertices. Write
\[
 E(f)=\sum_x\sum_\omega |f(x,\omega)|^2,\qquad E_j=E(f_j).
\]
The edge form \(\mathcal B\) satisfies \(\mathcal B(f_{j+1},f_j)=E_{j+1}\). For the admissible vectors, the decomposition \(\mathcal B=U+V\) obeys
\begin{equation}
 b^{56}|U(f,g)|^2\le E(f)E(g),\qquad
 b^{56}|V(f,g)|^2\le E(f)E(g).
\end{equation}
One part is controlled by counting rows of the graph, separating marked positions. The other part requires cancellation. For a window of width parameter \(Y=2^y\), a Gram matrix estimate bounds the squared operator norm by \(2^{15}Y^2/b^{63}\). Fourier inversion in the residue labels preserves the normalization. Removing diagonal coincidences across \(8000\) bands costs at most \(4^{8000}\) in the squared bound.

For the separation of phases, let \(\xi\) be a minor-arc frequency modulo \(G\). The lemma \id{GramGridSize.minor_arc} gives an integer \(b^{64}<r\le Y/b^{64}\) such that
\[
 \min_{k\in\Z}|h\xi/G-k|\ge (2r)^{-1}\qquad(0<2|h|\le r,\ h\in\Z).
\]
This controls how closely phases can approach one another on the short intervals used in estimating the Gram rows.

Regroup the edges by deletion and configuration. Injectivity of the endpoint map prevents multiplicity in the resulting energy sums. The average at each endpoint supplies a factor \(1/Y\), so the recombined estimate is
\[
 |U(f,g)|^2\le 4^{8000}\frac{2^{15}Y^2}{b^{63}}
       \frac{E(f)}Y\,\frac{E(g)}Y\le b^{-56}E(f)E(g).
\]
The last step uses \(2^{16015}\le b^7\), supplied by the lower bound on \(\lfloor\log_2 b\rfloor\) in the scale assumptions.

\sub{Iteration}
By (3), \(E_{j+1}^2\le4b^{-56}E_{j+1}E_j\). If \(E_{j+1}=0\) there is nothing to prove. Otherwise cancel it and use \(4\le b^4\). Thus \(b^{52q}E_q\le E_0\). This decay bounds the minor-arc moment. The major- and minor-arc arguments apply at the same admissible scales, yielding (2).
\source{Norms\quad \id{GramPhysical}, \id{GramCoprime}, \id{GramBudget}, \id{GramAssembly}, \id{GramFinish}.\\
Iteration and transfer\quad \id{MinorDecay}, \id{MinorMoment}, \id{MomentClosure}, \id{SignedGoal}.}

\parthead{7}{A single subset via characters}
Solving the congruences of Lemma~2 one at a time might give a different subset at each prime. We explain how Fourier analysis detects the failure of a single subset to realize all coordinates.

\sub{A finite dichotomy}
Let \(\pi:V\to G\) be a surjective homomorphism of finite abelian groups, and let \(u_i\in V\) for \(i\) in a finite set \(I\). Select each \(i\) independently with probability \(q\in(0,1)\) and write \(Z\) for the product of the selected elements. For \(y\in V\) write \(P_0=\Pr(\pi Z=\pi y)\).

\lead{Lemma 3.} Suppose \(E>0\) and
\begin{equation}
 |V|\bigl((1-q)^{|I|}+\exp(-q(1-q)E/2)\bigr)<|G|P_0 .
\end{equation}
Then either a nonempty subset has product \(y\), or some character \(\chi\) of \(V\) is nontrivial on \(\ker\pi\) and satisfies
\[
 \sum_{i\in I}|1-\chi(u_i)|^2<E.
\]

\lead{Proof.} By orthogonality of characters and independence,
\[
 |V|\Pr(Z=y)=\sum_{\chi\in\widehat V}\overline{\chi(y)}
                   \prod_{i\in I}(1-q+q\chi(u_i)).
\]
Characters trivial on the kernel contribute exactly \(|G|P_0\). For \(|z|=1\),
\[
 |1-q+qz|^2=1-q(1-q)|1-z|^2\le e^{-q(1-q)|1-z|^2}.
\]
If no exceptional character exists, all other terms together have absolute value at most \(|V|\exp(-q(1-q)E/2)\). By (4), \(\Pr(Z=y)>(1-q)^{|I|}\), where the right-hand side is the probability of selecting nothing. A nonempty solution follows.\markend

\sub{The order of choice}
The proof first chooses a represented class in a quotient built from the original pool of primes. A subsequent sieve supplies several possible auxiliary primes \(a\). Each \(a\) determines additional coordinates and a target in a larger group. The projected probability is bounded below uniformly for compatible targets. This is what allows the dichotomy to be used after \(a\) is specified.
For instance, if the initial inclusion probability is \(\rho\), the union of \(L\) independent samples has inclusion probability \(q=1-(1-\rho)^L\). Taking a union uses each index at most once. Controlling overlaps is necessary to preserve a lower bound for \(P_0\) in this passage.

\source{The full version with a prescribed quotient class is \id{OldHit.hit_or_near}. The proof of Lemma~3 isolates its Fourier step. See also \id{OldPrescription} and \id{OldQuotient}.}

\parthead{8}{The auxiliary prime and the bound}
\sub{Choosing the scales}
Fix \(B\). Once the sieve parameters are fixed, its estimates hold for all sufficiently large \(v\), say \(v\ge v_0\). Choose \(m\ge\max(B,v_0)\) satisfying (2) together with all the eventual conditions on \(m\). The construction gives \(v\ge m\). This order uses just one unbounded set of admissible values of \(m\). Two arbitrary infinite sets of scales need not intersect.

The sieve supplies a list of auxiliary primes \(a\in\res\) outside the original pool, with
\begin{equation}
 2^{v^8}<a\le 2^{v^8+2v^7},\qquad
 a^2-1=MJR,\quad M\mid d_*,\quad J\mid\gcd(T,a+1).
\end{equation}
The factors \(M,J,R\) are pairwise coprime. Write \(U(k)\) for the group of units modulo \(k\). In the group \(U(d_*)\times U(T)\times U(R)\) the desired product has coordinates \((y_1,-a^{-1},1)\), where \(ay_1=t\) in the first group, \(y_1\) has odd order and \(t^2\equiv1\pmod{d_*}\).

\sub{Excluding the obstruction}
For each eligible \(a\) whose target is missed, Lemma 3 provides a character close to \(1\) on the original primes. Decompose its component modulo \(T\) into local characters \(\nu_i\). Their orders enter through the product \(\prod_i\operatorname{ord}(\nu_i)\). This product can be large even when no single order dominates it.

If every choice fails, the character estimates give a prescribed lower bound on the number of distinct \(a\) with large products of local orders after every permitted deletion. In the opposite direction, averaging over squarefree moduli and counting distinct products of characters gives a realization and an admissible deletion with strictly fewer such \(a\). The decisive results are \id{MasterShortage.exists_shortage} and \id{MasterDeletion.product_of_sparse}.

\sub{Returning to the integers}
For the resulting subset we have \(C\equiv y_1\pmod{d_*}\), \(aC\equiv-1\pmod T\) and \(C\equiv1\pmod R\). Modulo \(M\), we have \(a^2\equiv t^2\equiv1\), so \(C^2\equiv1\). Odd order forces \(C\equiv1\pmod M\). Modulo \(J\), the equalities \(a\equiv aC\equiv-1\) likewise give \(C\equiv1\). Thus \(C\equiv1\pmod{a^2-1}\). We can apply Lemma~2 with \(JR\) as its remaining factor in place of \(R\).

Retaining the membership of \(a\) in the original list through the subset argument preserves (5), hence \(B<a<N\). This completes the proof outline.
\source{Selection and bound\quad \id{SieveBridge}, \id{HitPlan}, \id{Unbounded.product_of_plan}.\\
Congruences\quad \id{NegFifteenPhysical}, \id{NegFifteenSingle.rest_one}.}

\parthead{9}{Formal verification and provenance}
The entry point is \statements. In the namespace \id{BPSW.Statements}, \id{primes} proves acceptance of every prime and \id{common} gives the simultaneous result of Corollary~1. The theorem \id{refutations} proves, for each predicate \(T\) in the table of \S\,2,
\[
  \neg\bigl(\forall n\in\N,\ T(n)\longleftrightarrow n\text{ is prime}\bigr).
\]
Six equivalences, including \id{Enhanced2021_iff}, identify these predicates with the results of the executable Boolean tests on every natural input.

\sub{Source and reproduction}
\href{\projecturl}{\textsf{GitHub}\quad\id{ivanovmp/bpsw-refutation-lean}}%
\hfill\href{https://doi.org/\versiondoi}{\small\textsf{Zenodo DOI}\enspace\texttt{\versiondoi}}\par
\href{\projecturl/commit/\revision}{\textsf{Revision}\quad\texttt{\revision}}

The author reports a successful \href{\runurl}{GitHub Actions run 50636616101} on the initial commit. The \href{\runurl/job/156247204083}{verification job} took about 30 minutes. The two later commits leading to the revision above changed only \id{CITATION.cff}.

Lean~4.32.2\quad Mathlib\quad
\href{https://github.com/leanprover-community/mathlib4/commit/905b95818eb32af7874a58b427f50c1711a5e96c}{\id{905b95818eb32af7874a58b427f50c1711a5e96c}}\par
Install the prerequisites in \repofile{README.md}{README.md} and run these commands at the root of a fresh checkout.
\begin{quote}\small\ttfamily
bash scripts/check.sh\\
export PATH="\$HOME/.elan/bin:\$PATH"\\
\verb|lake env lean -j1 -s65536 --root . Statements.lean|
\end{quote}

The first command builds the project, checks 92 reports of axiom dependencies and replays 1,129 local modules against imported Mathlib. The verifier lists eight compiler-generated partial declarations excluded from replay. The last command displays the main statements and their dependencies directly. The final results use only \id{propext}, \id{Classical.choice} and \id{Quot.sound}.

\sub{References}
{\small
\setlength{\parskip}{4pt}
\byref{1}{C. Pomerance, J. L. Selfridge, S. S. Wagstaff, Jr. \href{https://doi.org/10.1090/S0025-5718-1980-0572872-7}{The pseudoprimes to \(25\cdot10^9\)}. \emph{Math. Comp.} \textbf{35} (1980), 1003--1026.}
\byref{2}{R. Baillie, S. S. Wagstaff, Jr. \href{https://doi.org/10.1090/S0025-5718-1980-0583518-6}{Lucas pseudoprimes}. \emph{Math. Comp.} \textbf{35} (1980), 1391--1417.}
\byref{3}{R. Baillie, A. Fiori, S. S. Wagstaff, Jr. \href{https://doi.org/10.1090/mcom/3616}{Strengthening the Baillie--PSW primality test}. \emph{Math. Comp.} \textbf{90} (2021), 1931--1955. \href{https://arxiv.org/abs/2006.14425}{arXiv:2006.14425}.}
\byref{4}{OpenAI. \href{https://github.com/openai/math/blob/main/preprints/The-Poisson-Dirichlet-Law-for-Prime-Predecessors-September-24-2026/paper.pdf}{The Poisson--Dirichlet law for prime predecessors}. Preprint, 24 September 2026, \S\S\,3--5.}
}
\sub{Authorship and use of AI}
{\small Mikhail Ivanov initiated the project, formulated the research objectives and oversaw the research process. OpenAI's GPT-6.3 Astra, assisted by subagents using GPT-6.3 Astra and GPT-6.2 Sol, developed the mathematical proof, formalized it in Lean 4 and prepared the manuscript.\par}

\end{document}